\documentclass[11pt, letterpaper, english]{amsart}
\usepackage{amsmath} 
\usepackage{amsthm} 
\usepackage{amssymb} 
\usepackage[dvipsnames]{xcolor}
\usepackage{amscd} 
\usepackage{mathtools}
\usepackage{booktabs}
\IfFileExists{algorithm2e.sty}{\usepackage[boxed]{algorithm2e}}{}
\usepackage{subcaption}

\usepackage{array} 
\usepackage[cal=boondoxo,scr=euler]{mathalfa}
\usepackage[backref=page,linktocpage]{hyperref} 
\usepackage{cleveref} 
\usepackage{caption} %
\usepackage{graphics,graphicx} 
\usepackage{tikz,tikz-cd} 

\usetikzlibrary{graphs,graphs.standard,calc}

\usetikzlibrary{decorations.pathreplacing}

\usepackage{enumerate} 

\DeclareMathAlphabet{\mathsf}{OT1}{\sfdefault}{m}{n}

\newcommand{\nocontentsline}[3]{}
\newcommand{\tocless}[2]{\bgroup\let\addcontentsline=\nocontentsline#1{#2}\egroup}

\hypersetup{
    colorlinks = true,
    linkbordercolor = {white},
    linkcolor = {NavyBlue},
    anchorcolor = {black},
    citecolor = {NavyBlue},
    filecolor = {cyan},
    menucolor = {NavyBlue},
    runcolor = {cyan},
    urlcolor = {NavyBlue}
}

\usepackage[margin=1.65in]{geometry} 

\usepackage{verbatim}

\usepackage{scalerel}

\newtheoremstyle{teoremas}
{12pt}
{13pt}
{\itshape}
{}
{\bfseries}
{}
{.5em}
{}

\theoremstyle{teoremas}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheoremstyle{definition}
{12pt}
{12pt}
{}
{}
{\bfseries}
{}
{.5em}
{}

\theoremstyle{definition}

\newcommand{\aaa}{\mathbf{a}}
\newcommand{\bbb}{\mathbf{b}}
\newcommand{\ccc}{\mathbf{c}}
\newcommand{\ddd}{\mathbf{d}}
\newcommand{\cdindex}{\widetilde{\Psi}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\rev}{\mathrm{rev}}
\newcommand{\HH}{\mathrm{H}}
\newcommand{\cdwords}{\mathbb{Z}\langle \ccc,\ddd\rangle}

\title{Nonnegativity of the complete $cd$-index}
\hypersetup{pdftitle={Nonnegativity of the complete cd-index}}

\begin{document}

\begin{abstract}
    We prove Billera and Brenti's conjecture that the complete $cd$-index of a Bruhat interval has nonnegative coefficients. As a consequence, we prove the conjecture of Ferroni, Matherne, and Vecchi on the $\gamma$-positivity of the $R$-Chow polynomials of Bruhat intervals. The idea is to keep track of the first edge of a path as we reverse a reflection order, one dihedral subgroup at a time.
\end{abstract}

\maketitle

\section{Introduction}

To compute the $cd$-index of a Bruhat interval $[u,v]$ one can fix a reflection order and record the ascents and descents along the maximal chains from $u$ to $v$.
What happens if we do the same for \emph{all} the directed paths from $u$ to $v$ in the Bruhat graph?

In their study of Kazhdan--Lusztig polynomials, Billera and Brenti \cite{billera-brenti} showed that the resulting polynomial can still be written in terms of $\ccc$ and $\ddd$.
They called it the \emph{complete $cd$-index} of $[u,v]$.

Consider, for instance, the interval $[1234,3412]$ in the symmetric group $\mathfrak{S}_4$. We have
\[
    \cdindex_{1234,3412}=\ccc^3+2\ccc\ddd+\ddd\ccc+\ccc.
\]
The first three terms constitute the usual $cd$-index.
The last term comes from multiplying by $(1\,3)$ and $(2\,4)$ in either order, giving two paths of length two, one ascending and one descending.

The purpose of this paper is to prove the following conjecture of Billera and Brenti \cite[Conjecture~6.1]{billera-brenti}.

\begin{theorem}\label{thm:main}
    Let $(W,S)$ be a Coxeter system and let $u,v\in W$ with $u<v$ in Bruhat order.
    Then the complete $cd$-index of $[u,v]$ has nonnegative coefficients.
\end{theorem}

With $\deg\ccc=1$ and $\deg\ddd=2$, the ordinary $cd$-index is the top homogeneous component.
Its nonnegativity follows from Karu's theorem for Gorenstein* posets \cite{karu-fans}, since Bruhat intervals are Eulerian and shellable.
Blanco \cite{blanco} described the complete $cd$-index of dihedral intervals and gave a method to compute it in universal Coxeter groups.
Karu \cite{karu} proved nonnegativity for words containing at most one $\ddd$, and Fan and He \cite{fan-he} for words of the form $\ddd\ccc^i\ddd\ccc^j$.

Our starting point is an observation of Karu \cite[Theorem~5.1]{karu}.
If we only consider paths whose first label belongs to an initial segment of the reflection order, the resulting polynomial can be written uniquely in the form
\[
    F(\ccc,\ddd)+\aaa G(\ccc,\ddd),
\]
where $\aaa$ stands for an ascent.
We will prove that, for a suitable choice of the reflection order, both $F$ and $G$ have nonnegative coefficients.
At first sight there is little to be gained from this, since taking all the paths gives $G=0$.
The point is that we can compute $F$ by looking at the first edge of a path.
To compute $G$ we will reverse the order in a number of steps, at each of which it will suffice to look at the first \emph{two} edges.
This will allow us to argue by induction.

As an application of Theorem~\ref{thm:main} we obtain the following conjecture of Ferroni, Matherne, and Vecchi \cite[Conjecture~6.13]{ferroni-matherne-vecchi}.

\begin{corollary}\label{cor:chow}
    The $R$-Chow polynomial of every Bruhat interval is $\gamma$-positive.
\end{corollary}

\section{Bruhat paths}

Let $T$ be the set of reflections of $(W,S)$ and let $\ell$ be the length function.
The Bruhat graph has a directed edge $x\xrightarrow{t}tx$ whenever $t\in T$ and $\ell(tx)>\ell(x)$.
The difference $\ell(tx)-\ell(x)$ is odd, but it need not be one.

For $t\in T$, let $\alpha_t$ be the corresponding positive root in the standard geometric representation of $W$.
A total order $\prec$ on $T$ is a \emph{reflection order} if, whenever $s\prec t$ and $\alpha_r$ is a linear combination of $\alpha_s$ and $\alpha_t$ with both coefficients strictly positive, we have $s\prec r\prec t$ \cite[(2.2)]{dyer}.

Let $\aaa$ and $\bbb$ be two noncommuting variables, and set
\[
    \ccc\coloneqq\aaa+\bbb,\qquad \ddd\coloneqq\aaa\bbb+\bbb\aaa.
\]
The weight $\wt_\prec(\Delta)$ of a path $\Delta$ with labels $t_1,\ldots,t_n$ is the word of length $n-1$ whose $i$-th letter is $\aaa$ if $t_i\prec t_{i+1}$ and $\bbb$ otherwise.
A path consisting of a single edge has weight $1$.
By \cite[Proposition~2.9]{billera-brenti}, we have
\begin{equation}\label{eq:paths}
    \cdindex_{u,v}(\ccc,\ddd)=\sum_{\Delta:u\to v}\wt_\prec(\Delta).
\end{equation}
Thus this sum is independent of the reflection order.
In fact, by \cite[Remark~4.13]{billera-brenti} and \cite[Corollary~1.5]{gao-et-al}, the complete $cd$-index is determined by the poset structure of $[u,v]$.

We fix $[u,v]$ and denote by $T_0$ the finite set of labels appearing in the interval.
By the subword property we may work in the standard parabolic subgroup on the support of $v$, since reflection orders restrict to this subgroup \cite[Remark~2.4(ii)]{dyer}.
In particular, we may assume that $S$ is finite.

\subsection{Restricting the first edge}

For an edge $e$ in $[u,v]$, let $\Phi_\prec(e)$ be the sum of the weights of all paths that start with $e$ and end at $v$.
For $u\leq x<v$ and $I\subseteq T_0$, let
\[
    \Phi_\prec(x,I)\coloneqq
    \sum_{\substack{t\in I\\x\to tx\leq v}}\Phi_\prec(x\to tx).
\]
Thus $\Phi_\prec(x,T_0)=\cdindex_{x,v}$.

We recall Karu's argument \cite[Section~5]{karu}.
His convention of labeling $x\to y$ by $x^{-1}y$ agrees with ours upon inverting all vertices.

\begin{lemma}\label{lem:first}
    Each of the above polynomials $\Phi$ can be written uniquely as
    \[
        \Phi=F+\aaa G,\qquad F,G\in\cdwords.
    \]
    Denote the corresponding polynomials by $F_\prec(e),G_\prec(e)$ and $F_\prec(x,I),G_\prec(x,I)$, respectively.
    If $e:x\xrightarrow{t}y$ and $y<v$, then
    \begin{equation}\label{eq:first}
        F_\prec(e)=\ccc F_\prec(y,I_t)+\ddd G_\prec(y,I_t),
        \qquad I_t\coloneqq\{s\in T_0:s\prec t\}.
    \end{equation}
\end{lemma}

\begin{proof}
    Let $\overline{\Phi}$ denote the polynomial obtained by interchanging $\aaa$ and $\bbb$ in $\Phi$.
    Since this operation fixes $\ccc$ and $\ddd$, we have
    \begin{equation}\label{eq:bar}
        \Phi-\overline{\Phi}=(\aaa-\bbb)G,
    \end{equation}
    which proves uniqueness since left multiplication by $\aaa-\bbb$ is injective.

    We argue by induction on $\ell(v)-\ell(x)$.
    If $y=v$, then $\Phi_\prec(e)=1$.
    Otherwise, write $\Phi_\prec(y,I_t)=F+\aaa G$.
    Since two consecutive labels cannot coincide, we obtain
    \begin{align*}
        \Phi_\prec(e)
        &=\aaa\big(\cdindex_{y,v}-F-\aaa G\big)+\bbb(F+\aaa G)\\
        &=\ccc F+\ddd G+\aaa\big(\cdindex_{y,v}-2F-\ccc G\big).
    \end{align*}
    This proves the assertion for $e$.
    Adding over the first edges gives the result for $\Phi_\prec(x,I)$.
\end{proof}

Notice that $G_\prec(e)$ may well have negative coefficients.
Already in an interval of rank two the two edges leaving the bottom element yield $\aaa$ and $\bbb=\ccc-\aaa$, in increasing order of their labels.
This explains why we consider initial segments.

\section{Reversing a reflection order}

Fix a linear form $h$ positive on the simple roots and put $p_t\coloneqq\alpha_t/h(\alpha_t)$.
We say that an order on $T_0$ is \emph{geometric} if it orders the points $p_t$ by increasing values of a linear form $f$, without ties.
Such an order extends to a reflection order.
Indeed, we can perturb $f$ without changing the order on $T_0$ so as to avoid the countably many equalities $f(p_s)=f(p_t)$ for distinct $s,t\in T$.
The assertion follows since normalizing a positive linear combination of two roots gives a point between the two normalized roots.

For each plane $P$ spanned by two roots indexed by $T_0$, let $B_P\coloneqq\{t\in T_0:\alpha_t\in P\}$.

\begin{lemma}\label{lem:reverse}
    For a generic choice of $h$, every geometric order $\prec$ can be reversed by a sequence of geometric orders
    \[
        \prec\;=\;\prec_0,\ \prec_1,\ \ldots,\ \prec_N\;=\;\prec^{\rev}
    \]
    in which each step consists of reversing a consecutive block $B_P$.
    Each plane occurs exactly once.
\end{lemma}

\begin{proof}
    Choose $h$ so that it does not vanish identically on any line of intersection of two distinct planes under consideration.
    In particular, the lines $P\cap\ker h$ are pairwise distinct.
    For distinct $s,t\in B_P$, the difference $p_s-p_t$ spans $P\cap\ker h$.

    Let $f$ induce $\prec$, and order the points according to $g+\lambda f$, where $g$ is a generic linear form and $\lambda$ decreases from $+\infty$ to $-\infty$.
    For each $P$ there is exactly one value of $\lambda$ for which $g+\lambda f$ vanishes on $P\cap\ker h$.
    These values are distinct, since a coincidence for two distinct lines imposes a nontrivial linear equation on $g$.
    At each such value precisely the points indexed by $B_P$ tie, and their order is reversed.
\end{proof}

Henceforth we fix $h$ as in Lemma~\ref{lem:reverse}.
Notice that, immediately before reversing a block, its elements are still in their original relative order, since any two roots span a unique plane.

\subsection{Paths in a dihedral group}

The reflections whose roots lie in $P$ form the set of reflections of a dihedral reflection subgroup $D$ of $W$.
Writing a coset of $D$ as $Dz$ with $z$ of minimum length, the map $w\mapsto wz$ identifies the labeled Bruhat graph of $D$ with the one induced on $Dz$.
We refer to \cite[Proposition~2.7 and Remark~2.11]{dyer-et-al} for these facts.
By the \emph{rank} of $wz$ in this coset we mean $\ell_D(w)$, which should not be confused with $\ell(wz)-\ell(z)$.

The reflections of $D$ are precisely its elements of odd length.
Thus $x\to y$ is an edge if and only if $\ell_D(y)-\ell_D(x)$ is a positive odd integer.
If we fix the endpoints of a path and the ranks of its internal vertices, we have two choices for each internal vertex, independently of all the others.
The following observation explains why this is useful.
See also \cite[Lemma~3.20 and Proposition~4.6]{esposito-marietti-stella}.

\begin{lemma}\label{lem:dihedral}
    Fix a reflection order in a dihedral group. Whether a path has an ascent or a descent at an internal vertex depends only on that vertex.
    Of the two choices at any given intermediate rank, one gives an ascent and the other a descent.
    For a fixed preceding vertex, the choice giving an ascent has the smaller incoming label.
\end{lemma}

\begin{proof}
    Let $s\prec t$ be the two simple reflections and put $m=\operatorname{ord}(st)$, possibly infinite.
    For $1\leq k\leq m$ denote by $s_k$ and $t_k$ the alternating words of length $2k-1$ beginning with $s$ and $t$, respectively.
    These are the $k$-th reflections from the beginning and from the end of the reflection order \cite[(2.1)]{dyer}.

    Let $x$ and $y$ be the two elements of rank $j$, with reduced expressions starting with $s$ and $t$, respectively.
    For any preceding vertex $w$ of rank $i$, the incoming labels $xw^{-1}$ and $yw^{-1}$ are $s_k$ and $t_{k'}$ for some $k,k'$ with $k+k'=j+1$.
    Indeed, in one of the two products all $i$ letters of $w^{-1}$ cancel, and in the other the concatenation is alternating.
    Thus the two alternating expressions, possibly nonreduced, have lengths $j-i$ and $j+i$.
    Since $k+k'\leq m$, we have $s_k\prec t_{k'}$.

    There are exactly $j$ edges entering $x$, one for each element of rank $j-1,j-3,\ldots$.
    Their labels are distinct and, by the preceding argument, all belong to $\{s_1,\ldots,s_j\}$.
    Hence they exhaust this initial segment.
    Thus every outgoing label at $x$ is larger than every incoming label.
    The same argument at $y$ gives the opposite inequality.
\end{proof}

\subsection{The effect of reversing one block}
In the proof of \cite[Theorem~5.1]{esposito-marietti-stella}, Esposito, Marietti, and Stella pair increasing paths before and after a braid move.
We use a similar idea for arbitrary paths, keeping track of the first label.

Suppose that $\prec'$ is obtained from $\prec$ by reversing a consecutive block $B=B_P$.
Given two consecutive edges $x\to y\to z$ in $[u,v]$ with labels in $B$, denote by $y'$ the other vertex of the same rank as $y$ in the corresponding dihedral coset.
The path $x\to y'\to z$ is still directed, so $y'$ belongs to $[u,v]$ and both new labels belong to $B$.

Let $I\subseteq T_0$ be such that $I\cap B$ is an initial segment of $B$ for $\prec$.
We denote by $\mathscr{E}_B(x,I)$ the set of paths $x\to y\to z$ as above for which the label of $x\to y$ belongs to $I$ and the label of $x\to y'$ does not.

\begin{lemma}\label{lem:block}
    With the above notation, we have
    \begin{equation}\label{eq:block}
        \Phi_\prec(x,I)-\Phi_{\prec'}(x,I)
        =(\aaa-\bbb)
        \sum_{(x\to y\to z)\in\mathscr{E}_B(x,I)}
            \Phi_\prec(y\to z).
    \end{equation}
\end{lemma}

\begin{proof}
    In a path from $x$ to $v$, consider all maximal stretches of consecutive edges whose labels belong to $B$.
    In each stretch fix the endpoints and the ranks of the internal vertices in the dihedral coset, leaving the rest of the path unchanged.
    The two choices at each internal vertex are independent and all new labels in the stretch still belong to $B$.
    Thus the stretches stay in the same positions and we have partitioned the paths into sets of size $2^k$, where $k$ counts the internal vertices of the stretches.

    What happens if we require that the first label belong to $I$?
    In each set, either we discard all the paths, we keep all of them, or we keep exactly half of them.
    Indeed, only the choice of the vertex immediately following $x$ can affect the first label.
    The last case occurs precisely when the paths we keep begin with a pair of edges in $\mathscr{E}_B(x,I)$.

    Now switch every vertex for which we still have a choice, and reverse the order on $B$.
    This pairs the paths we kept in the two orders.
    At each vertex where we changed our choice the two operations cancel each other by Lemma~\ref{lem:dihedral}.
    Any comparison involving a label outside $B$ is unaffected, since $B$ is consecutive.

    The only comparison left to consider is the first one when the choice was forced.
    In this case we kept the smaller of the two incoming labels, so an ascent becomes a descent.
    Thus a word $\aaa w$ is paired with $\bbb w$.
    For each $x\to y\to z$ in $\mathscr{E}_B(x,I)$ every continuation from $z$ to $v$ is allowed, so the sum of the words $w$ is precisely $\Phi_\prec(y\to z)$.
\end{proof}

For instance, take the dihedral group $I_2(5)$ with simple reflections $s\prec t$, and consider the paths with successive ranks $0,1,4,5$.
Of the four such paths, exactly two start with the label $s$.
Their weights add up to $\aaa\aaa+\aaa\bbb=\aaa\ccc$.
After reversing the order the same two paths give $\bbb\bbb+\bbb\aaa=\bbb\ccc$, so the difference is $(\aaa-\bbb)\ccc$.

\section{Proof of the main result}

\begin{proposition}\label{prop:positive}
    For every geometric order $\prec$, every $u\leq x<v$ and every initial segment $I$ of $\prec$, both $F_\prec(x,I)$ and $G_\prec(x,I)$ have nonnegative coefficients.
\end{proposition}

\begin{proof}
    We argue by induction on $\ell(v)-\ell(x)$, the case of rank one being clear.
    By \eqref{eq:first} and the induction hypothesis, $F_\prec(e)$ has nonnegative coefficients for every edge $e$ leaving $x$.
    Adding over the edges with labels in $I$ proves the assertion for $F_\prec(x,I)$.

    To deal with $G_\prec(x,I)$, take a sequence of orders as in Lemma~\ref{lem:reverse} and let $B_i$ be the block reversed at the $i$-th step.
    We keep the set $I$ fixed throughout.
    Although $I$ need no longer be an initial segment of $\prec_{i-1}$, its intersection with $B_i$ is an initial segment of $B_i$, since the order there still agrees with $\prec$.

    Since reversing the order interchanges ascents and descents, summing \eqref{eq:block} over all steps and using \eqref{eq:bar} gives
    \begin{align*}
        (\aaa-\bbb)G_\prec(x,I)
        &=\Phi_\prec(x,I)-\overline{\Phi_\prec(x,I)}\\
        &=(\aaa-\bbb)\sum_{i=1}^N
        \sum_{(x\to y\to z)\in\mathscr{E}_{B_i}(x,I)}
        \Phi_{\prec_{i-1}}(y\to z).
    \end{align*}
    Cancelling $\aaa-\bbb$ on the left and using the uniqueness in Lemma~\ref{lem:first} gives
    \begin{equation}\label{eq:second}
        G_\prec(x,I)=\sum_{i=1}^N
        \sum_{(x\to y\to z)\in\mathscr{E}_{B_i}(x,I)}
        F_{\prec_{i-1}}(y\to z).
    \end{equation}
    Indeed, the left-hand side is already a polynomial in $\ccc$ and $\ddd$.
    Each summand is nonnegative by the first part of the argument applied at $y$, since $x<y$ and $\prec_{i-1}$ is geometric.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
    Take $x=u$ and $I=T_0$ in Proposition~\ref{prop:positive}.
    In this case $\Phi_\prec(u,T_0)=\cdindex_{u,v}$, so by uniqueness $F_\prec(u,T_0)=\cdindex_{u,v}$ and $G_\prec(u,T_0)=0$.
\end{proof}

Equations~\eqref{eq:first} and~\eqref{eq:second} give a rule for counting the coefficient of a $cd$-word.
Start at $F_\prec(u,T_0)$.
At $F_\prec(x,I)$ choose an edge with label in $I$.
At $G_\prec(x,I)$ choose two edges as in \eqref{eq:second} and switch to $\prec_{i-1}$.
Upon reaching $v$, count the path if and only if the word is empty.
Otherwise remove the first letter, discarding the path if there is none.
Continue at the new vertex with $F$ for $\ccc$ and $G$ for $\ddd$, using $I_t$ for the last label $t$ in the current order.
For fixed reversing sequences no path is counted twice, since the two labels in \eqref{eq:second} determine $i$.

\subsection{The \texorpdfstring{$R$}{R}-Chow polynomial}

Recall that the $R$-Chow polynomials, also called Coxeter Chow polynomials, are given recursively by $\HH_{u,u}(x)=1$ and
\[
    \HH_{u,v}(x)=\sum_{u<z\leq v}\frac{R_{u,z}(x)}{x-1}\HH_{z,v}(x),
\]
where $R_{u,z}(x)$ is the usual $R$-polynomial. Gao, Gui, Zeng, and Zhang \cite{gao-et-al} realized $\HH_{u,v}(x)$ as the Hilbert series of the Chow ring of $[u,v]$.

\begin{proof}[Proof of Corollary~\ref{cor:chow}]
    We may assume that $r=\ell(v)-\ell(u)>0$.
    By \cite[Theorem~6.10]{ferroni-matherne-vecchi}, we have
    \[
        \HH_{u,v}(x)=x^{\frac{r-1}{2}}\,
        \cdindex_{u,v}\big(x^{-1/2}+x^{1/2},2\big).
    \]
    Each occurrence of a word with $p$ letters $\ccc$ and $q$ letters $\ddd$ contributes
    \[
        2^q x^i(1+x)^{r-1-2i},\qquad i=\frac{r-1-p}{2}.
    \]
    By \eqref{eq:paths}, $p+2q$ is one less than the length of a path from $u$ to $v$. Since every edge increases length by an odd number, $p+2q\leq r-1$ and $p+2q\equiv r-1\pmod{2}$. Hence $i$ is a nonnegative integer, and Theorem~\ref{thm:main} gives the desired nonnegativity in the $\gamma$-basis.
\end{proof}

For instance, going back to the example in the introduction, we obtain
\[
    \HH_{1234,3412}(x)=(1+x)^3+7x(1+x).
\]
The terms $2\ccc\ddd$, $\ddd\ccc$, and $\ccc$ contribute $4$, $2$, and $1$ to the coefficient $7$, respectively.

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}